\documentclass[11pt]{article}

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{hyperref}
\usepackage{microtype}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}

\title{Exact Modular Inverse Pairing, Generalized Wilson Products,\\ and Prime Characterization Theorems}
\author{Jaden Wong}
\date{January 2027}

\begin{document}
\maketitle

\begin{abstract}
We present a unified, completely self-contained formalization in Lean~4.37.1 (without Mathlib or external dependencies) of the classical modular product theorems of Wilson, Fermat, and Gauss, derived from a single list-theoretic involution pairing principle. Starting from a verified extended Euclidean algorithm $\mathrm{extGcd}$ and canonical modular inverse $\mathrm{invMod}_n(a)$, we prove: (1)~B\'ezout's identity, Euclid's lemma, and the exact self-inverse classification modulo a prime $p$, $a^2 \equiv 1 \pmod{p} \iff a \equiv \pm 1 \pmod{p}$; (2)~the general involution pairing theorem reducing any modular product over a duplicate-free list closed under a multiplicative inverse involution to the product of its fixed points; (3)~Wilson's Theorem and its exact converse, $(n-1)! \equiv n-1 \pmod{n} \iff n$ is prime for all $n \ge 2$; (4)~Fermat's Little Theorem in both unit form $a^{p-1} \equiv 1 \pmod{p}$ ($p \nmid a$) and universal form $a^p \equiv a \pmod{p}$, obtained by cancelling $(p-1)!$ via Wilson's Theorem; and (5)~the complete Gauss generalization of Wilson's Theorem for the product $U(n) = \prod_{\substack{1 \le a < n \\ \gcd(a,n)=1}} a$, proving $U(n)^2 \equiv 1 \pmod{n}$, the exact parity criterion $U(n) \equiv 1 \pmod{n} \iff |S(n)| \equiv 0 \pmod{4}$ via negation pairing on the set $S(n)$ of self-inverses, the exact CRT multiplicity formula $|S(m_1 m_2)| = |S(m_1)|\,|S(m_2)|$ for coprime $m_1, m_2 \ge 2$, and the full biconditional classification $U(n) \equiv n - 1 \pmod{n} \iff n \in \{2, 4, p^k, 2p^k\}$ for an odd prime $p$ and $k \ge 1$. Every theorem is machine-checked with zero \texttt{sorry}, zero \texttt{admit}, zero \texttt{native\_decide}, and only the standard Lean axioms (\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}).
\end{abstract}

\section{Introduction}

The multiplicative structure of the unit group $(\mathbb{Z}/n\mathbb{Z})^\times$ governs some of the oldest and most celebrated characterizations in elementary number theory. Wilson's theorem states that $(p-1)! \equiv -1 \pmod{p}$ for every prime $p$, a result first proved by Lagrange~\cite{lagrange1771} together with its converse characterization of primality. Fermat's little theorem asserts that $a^{p-1} \equiv 1 \pmod{p}$ whenever $p \nmid a$, and Gauss~\cite{gauss1801} extended Wilson's congruence to arbitrary moduli $n \ge 2$ by proving that the product of all reduced residues modulo $n$ satisfies
\[
  U(n) := \prod_{\substack{1 \le a < n \\ \gcd(a, n) = 1}} a \equiv
  \begin{cases}
    -1 \pmod{n} & \text{if } n \in \{2, 4, p^k, 2p^k\}\ (p \text{ odd prime},\ k \ge 1), \\
    \phantom{-}1 \pmod{n} & \text{otherwise.}
  \end{cases}
\]
Standard textbook treatments (e.g., Hardy--Wright~\cite{hardywright1979}) typically rely on primitive roots to establish Gauss's generalization. In contrast, our formalization derives \emph{all} of these theorems directly from two elementary, purely combinatorial involution pairing principles over duplicate-free lists:
\begin{enumerate}
  \item \emph{Inverse pairing} ($x \mapsto x^{-1} \bmod n$), which reduces any product of units closed under inversion to the product of its self-inverse elements $S(n) = \{a \in (\mathbb{Z}/n\mathbb{Z})^\times : a^2 \equiv 1 \pmod{n}\}$.
  \item \emph{Negation pairing} ($x \mapsto n - x$), which is fixed-point-free on $S(n)$ for all $n \ge 3$ and pairs elements into pairs with product $x(n - x) \equiv -1 \pmod{n}$. Consequently, $|S(n)| = 2k$ is always even and $U(n) \equiv (-1)^k \pmod{n}$.
\end{enumerate}
Combined with an explicit Chinese Remainder Theorem (CRT) bijection showing $|S(m_1 m_2)| = |S(m_1)|\,|S(m_2)|$ for coprime $m_1, m_2 \ge 2$, this yields the full Gauss--Wilson biconditional \emph{without} primitive roots or heavy algebraic machinery.

All definitions and proofs are formalized from first principles in Lean~4.37.1 inside \texttt{HexagonPapers.Paper26}, with no Mathlib and no external imports. The standalone Lean package is provided in \texttt{anc/}.

\section{Extended Euclidean Algorithm and Modular Inverses}

We define the recursive extended Euclidean algorithm $\mathrm{extGcd} : \mathbb{N} \times \mathbb{N} \to \mathbb{Z} \times \mathbb{Z}$ by
\[
  \mathrm{extGcd}(0, b) = (0, 1), \qquad
  \mathrm{extGcd}(a+1, b) = \bigl(y - \lfloor b/(a+1)\rfloor x,\; x\bigr)
\]
where $(x, y) = \mathrm{extGcd}(b \bmod (a+1),\; a+1)$. Termination follows immediately from $b \bmod (a+1) < a+1$.

\begin{theorem}[B\'ezout's Identity, \texttt{extGcd\_bezout}]
For all $a, b \in \mathbb{N}$, writing $(x, y) = \mathrm{extGcd}(a, b)$, we have
\[
  a x + b y = \gcd(a, b)
\]
in $\mathbb{Z}$.
\end{theorem}

For $n \ge 2$ and $a \in \mathbb{N}$, we define the canonical modular inverse $\mathrm{invMod}_n(a) := \mathrm{toNat}(x \bmod n) \in [0, n)$, where $x = (\mathrm{extGcd}(a, n))_1$ and $\bmod$ denotes Euclidean remainder on $\mathbb{Z}$ (always nonnegative for $n > 0$).

\begin{proposition}[Inverse Properties]
For all $n \ge 2$ and $a, b \in \mathbb{N}$ with $\gcd(a, n) = 1$:
\begin{enumerate}
  \item $0 < \mathrm{invMod}_n(a) < n$ and $\gcd(\mathrm{invMod}_n(a), n) = 1$;
  \item $(a \cdot \mathrm{invMod}_n(a)) \bmod n = (\mathrm{invMod}_n(a) \cdot a) \bmod n = 1$ (\texttt{mul\_invMod\_mod\_eq\_one});
  \item if $b < n$ and $(a b) \bmod n = 1$, then $b = \mathrm{invMod}_n(a)$ (\texttt{invMod\_unique});
  \item if $a < n$, then $\mathrm{invMod}_n(\mathrm{invMod}_n(a)) = a$ (\texttt{invMod\_invMod});
  \item if $a < n$, then $\mathrm{invMod}_n(a) = a \iff (a^2) \bmod n = 1$ (\texttt{invMod\_eq\_self\_iff}).
\end{enumerate}
\end{proposition}

From B\'ezout's identity we directly deduce Euclid's lemma (\texttt{dvd\_mul\_of\_coprime}): if $\gcd(a, b) = 1$ and $a \mid bc$, then $a \mid c$. Defining primality by
\[
  \mathrm{IsPrime}(p) \iff 2 \le p \;\land\; \forall d,\ d \mid p \implies (d = 1 \lor d = p),
\]
we obtain \texttt{prime\_dvd\_mul}: $p \mid ab \implies p \mid a \lor p \mid b$, and the exact characterization of square roots of unity modulo a prime.

\begin{theorem}[Self-Inverses Modulo a Prime, \texttt{self\_inverse\_mod\_prime}]
If $p$ is prime and $a \in \mathbb{N}$, then
\[
  (a^2) \bmod p = 1 \iff a \bmod p = 1 \;\lor\; a \bmod p = p - 1.
\]
\end{theorem}

\section{General Involution Pairing}

\begin{theorem}[Involution Pairing, \texttt{list\_prod\_mod\_involution}]
Let $L$ be a duplicate-free list of natural numbers, $n \in \mathbb{N}$, and $f : \mathbb{N} \to \mathbb{N}$ a function satisfying:
\begin{enumerate}
  \item $f(x) \in L$ for all $x \in L$ (closure);
  \item $f(f(x)) = x$ for all $x \in L$ (involution);
  \item $(x \cdot f(x)) \bmod n = 1$ for all $x \in L$ (inverse pairing).
\end{enumerate}
Then
\[
  \Bigl(\prod_{x \in L} x\Bigr) \bmod n = \Bigl(\prod_{\substack{x \in L \\ f(x) = x}} x\Bigr) \bmod n.
\]
\end{theorem}

\begin{proof}[Proof sketch]
By strong induction on $|L|$: if $L = x :: t$ and $f(x) = x$, we keep $x$ and apply the induction hypothesis to $t$ (which remains closed under $f$ because $f$ is an involution). If $f(x) \ne x$, then $f(x) \in t$; erasing $f(x)$ produces $t'$ of length $|L| - 2$ closed under $f$, and $(x \cdot t).\mathrm{prod} = (x \cdot f(x)) \cdot t'.\mathrm{prod} \equiv t'.\mathrm{prod} \pmod{n}$. Because neither $x$ nor $f(x)$ is a fixed point, the fixed-point product of $L$ equals that of $t'$ up to permutation.
\end{proof}

We also prove a companion \emph{free involution pairing} theorem (\texttt{list\_prod\_mod\_free\_involution}): if $g$ is a fixed-point-free involution on a duplicate-free list $L$ with $(x \cdot g(x)) \bmod n = c \bmod n$ for all $x \in L$, then there exists $k \in \mathbb{N}$ with $|L| = 2k$ and $(\prod_{x \in L} x) \bmod n = c^k \bmod n$.

\section{Wilson's Theorem, Its Converse, and Fermat's Little Theorem}

Applying \texttt{list\_prod\_mod\_involution} to $L = [1, 2, \dots, p-1]$ with $f = \mathrm{invMod}_p$ and invoking \texttt{self\_inverse\_mod\_prime} identifies the fixed points as $\{1, p-1\}$ for every odd prime $p$ (and $\{1\}$ for $p = 2$).

\begin{theorem}[Wilson's Theorem and Converse, \texttt{wilson\_prime}, \texttt{wilson\_iff\_prime}]
For every integer $n \ge 2$,
\[
  (n - 1)! \bmod n = n - 1 \iff \mathrm{IsPrime}(n).
\]
\end{theorem}

\begin{proof}
For prime $p$, the theorem follows directly from inverse pairing ($p = 2$ by computation; $p \ge 3$ gives $1 \cdot (p-1) = p - 1$). Conversely, if $n \ge 2$ is not prime, there exists a proper divisor $d \mid n$ with $1 < d < n$. Then $d \le n - 1$ implies $d \mid (n-1)!$. Since $d \mid n$ and $(n-1)! \bmod n = n - 1$, we get $d \mid (n - 1)$ and hence $d \mid (n - (n-1)) = 1$, contradicting $d > 1$.
\end{proof}

\begin{theorem}[Fermat's Little Theorem, \texttt{fermat\_little}, \texttt{fermat\_little\_all}]
Let $p$ be prime and $a \in \mathbb{N}$.
\begin{enumerate}
  \item If $p \nmid a$, then $a^{p-1} \bmod p = 1$.
  \item For every $a \in \mathbb{N}$, $a^p \bmod p = a \bmod p$.
\end{enumerate}
\end{theorem}

\begin{proof}
For $p \nmid a$, the map $x \mapsto (ax) \bmod p$ is an injective self-map on the duplicate-free list $L = [1, \dots, p-1]$ (injectivity uses $\mathrm{invMod}_p(a)$), so its image is a permutation of $L$. Equating products modulo $p$ gives
\[
  a^{p-1}(p-1)! \equiv (p-1)! \pmod{p}.
\]
By Wilson's theorem, $(p-1)! \equiv p - 1 \pmod{p}$; multiplying both sides by $p - 1$ and using $(p-1)^2 \equiv 1 \pmod{p}$ immediately yields $a^{p-1} \equiv 1 \pmod{p}$. The universal form follows by splitting on $p \mid a$ versus $p \nmid a$.
\end{proof}

\section{Gauss's Generalization of Wilson's Theorem}

Let $\mathrm{unitsList}(n) = [a \in [1, n-1] : \gcd(a, n) = 1]$, $U(n) = \prod_{a \in \mathrm{unitsList}(n)} a$, and $S(n) = [a \in \mathrm{unitsList}(n) : a^2 \bmod n = 1]$.

\begin{theorem}[Reduction to Self-Inverses and Negation Parity]
For every $n \ge 2$:
\begin{enumerate}
  \item $U(n) \bmod n = \bigl(\prod_{a \in S(n)} a\bigr) \bmod n$ (\texttt{unitsProd\_mod\_eq\_selfInv});
  \item $U(n)^2 \bmod n = 1$ (\texttt{unitsProd\_sq\_mod\_one});
  \item if $n \ge 3$, there exists $k \in \mathbb{N}$ such that $|S(n)| = 2k$ and $U(n) \bmod n = (n - 1)^k \bmod n$ (\texttt{unitsProd\_mod\_eq\_neg\_one\_pow});
  \item if $n \ge 3$, $U(n) \bmod n = 1 \iff |S(n)| \bmod 4 = 0$ (\texttt{unitsProd\_mod\_eq\_one\_iff\_card}).
\end{enumerate}
\end{theorem}

We next determine $S(n)$ explicitly for prime powers and twice odd prime powers:
\begin{itemize}
  \item \textbf{Odd prime powers $p^k$} ($p$ odd prime, $k \ge 1$): since $p$ cannot divide both $a - 1$ and $a + 1$, $p^k \mid (a-1)(a+1)$ implies $p^k \mid (a-1)$ or $p^k \mid (a+1)$. Hence $S(p^k) = \{1, p^k - 1\}$ and $U(p^k) \bmod p^k = p^k - 1$ (\texttt{gauss\_wilson\_odd\_prime\_pow}).
  \item \textbf{Twice odd prime powers $2p^k$} ($p$ odd prime, $k \ge 1$): any self-inverse $x$ is odd and satisfies $x \equiv \pm 1 \pmod{p^k}$, forcing $x \in \{1, 2p^k - 1\}$. Hence $U(2p^k) \bmod 2p^k = 2p^k - 1$ (\texttt{gauss\_wilson\_two\_odd\_prime\_pow}).
  \item \textbf{Powers of two $2^k$} ($k \ge 3$): one of the consecutive even integers $a-1, a+1$ is not divisible by $4$, forcing $2^{k-1}$ to divide the other. Thus $S(2^k) = \{1, 2^{k-1} - 1, 2^{k-1} + 1, 2^k - 1\}$ has cardinality $4$, giving $U(2^k) \bmod 2^k = 1$ (\texttt{gauss\_wilson\_pow\_two}).
\end{itemize}

For coprime moduli $m_1, m_2 \ge 2$, we construct the explicit CRT representative
\[
  \mathrm{crtPair}(m_1, m_2, r_1, r_2) = (r_1 \bmod m_1) + m_1 \cdot \Bigl(\mathrm{invMod}_{m_2}(m_1)\,\bigl((r_2 \bmod m_2) + m_2 - ((r_1 \bmod m_1) \bmod m_2)\bigr) \bmod m_2\Bigr),
\]
prove that it lies in $[0, m_1 m_2)$ and satisfies $\mathrm{crtPair} \equiv r_i \pmod{m_i}$ ($i = 1, 2$), and establish the bijection between $S(m_1) \times S(m_2)$ and $S(m_1 m_2)$.

\begin{theorem}[CRT Self-Inverse Multiplicity, \texttt{selfInvList\_length\_mul\_coprime}]
If $m_1, m_2 \ge 2$ and $\gcd(m_1, m_2) = 1$, then $|S(m_1 m_2)| = |S(m_1)| \cdot |S(m_2)|$. Consequently, if $m_1, m_2 \ge 3$ are coprime, then $4 \mid |S(m_1 m_2)|$ and $U(m_1 m_2) \bmod (m_1 m_2) = 1$ (\texttt{gauss\_wilson\_coprime\_mul}).
\end{theorem}

Combining the factorization dichotomy (\texttt{gauss\_wilson\_dichotomy}) with the cases above yields the complete Gauss--Wilson classification.

\begin{theorem}[Gauss's Generalization of Wilson's Theorem, \texttt{gauss\_wilson\_iff}]
For every integer $n \ge 2$,
\[
  U(n) \bmod n = n - 1 \iff n = 2 \;\lor\; n = 4 \;\lor\; \exists p, k,\ \bigl(\mathrm{IsPrime}(p) \land p \text{ odd} \land k \ge 1 \land (n = p^k \lor n = 2p^k)\bigr).
\]
\end{theorem}

\section{Worked Examples}

All numerical values below were evaluated directly inside Lean~4.37.1 using \texttt{\#eval} on the verified definitions in \texttt{HexagonPapers.Paper26}.

\begin{table}[h]
\centering
\small
\begin{tabular}{@{}rrrr@{\hspace{2em}}rrrr@{}}
\toprule
$n$ & $(n-1)!\bmod n$ & $U(n)\bmod n$ & $S(n)$ & $n$ & $(n-1)!\bmod n$ & $U(n)\bmod n$ & $S(n)$ \\
\midrule
2  & 1  & 1  & $[1]$           & 12 & 0 & 1  & $[1,5,7,11]$ \\
3  & 2  & 2  & $[1,2]$         & 13 & -- & 12 & $[1,12]$ \\
4  & 2  & 3  & $[1,3]$         & 14 & -- & 13 & $[1,13]$ \\
5  & 4  & 4  & $[1,4]$         & 15 & -- & 1  & $[1,4,11,14]$ \\
6  & 0  & 5  & $[1,5]$         & 16 & -- & 1  & $[1,7,9,15]$ \\
7  & 6  & 6  & $[1,6]$         & 17 & -- & 16 & $[1,16]$ \\
8  & 0  & 1  & $[1,3,5,7]$     & 18 & -- & 17 & $[1,17]$ \\
9  & 0  & 8  & $[1,8]$         & 19 & -- & 18 & $[1,18]$ \\
10 & 0  & 9  & $[1,9]$         & 20 & -- & 1  & $[1,9,11,19]$ \\
11 & 10 & 10 & $[1,10]$        &    &    &    & \\
\bottomrule
\end{tabular}
\caption{Verified values of Wilson's factorial residue $(n-1)!\bmod n$ ($2 \le n \le 12$), Gauss's unit product $U(n)\bmod n$, and self-inverse list $S(n)$ ($2 \le n \le 20$).}
\end{table}

\begin{example}[Modular Inverses and Fermat Residues mod $7$]
For $p = 7$, \texttt{\#eval} confirms the inverse pairs $(1,1)$, $(2,4)$, $(3,5)$, $(6,6)$:
\[
  \bigl[(a, \mathrm{invMod}_7(a), (a \cdot \mathrm{invMod}_7(a)) \bmod 7)\bigr]_{a=1}^{6}
  = [(1,1,1),(2,4,1),(3,5,1),(4,2,1),(5,3,1),(6,6,1)].
\]
Similarly, evaluating $(a, a^6 \bmod 7, a^7 \bmod 7)$ for $1 \le a \le 10$ produces
\[
  [(1,1,1),(2,1,2),(3,1,3),(4,1,4),(5,1,5),(6,1,6),(7,0,0),(8,1,1),(9,1,2),(10,1,3)].
\]
\end{example}

\section{Formal Verification Summary}

Table~\ref{tab:verification} maps the principal results of this paper to their exact Lean~4.37.1 declarations in \texttt{HexagonPapers.Paper26}. All declarations were compiled as a standalone package in \texttt{anc/} via \texttt{lake build} and audited via \texttt{\#print axioms}; every theorem depends exclusively on the standard Lean axioms \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}.

\begin{table}[h]
\centering
\small
\begin{tabular}{@{}lll@{}}
\toprule
Result & Lean Declaration & Axioms \\
\midrule
B\'ezout's identity & \texttt{extGcd\_bezout} & standard \\
Modular inverse correctness & \texttt{mul\_invMod\_mod\_eq\_one} & standard \\
Inverse involution & \texttt{invMod\_invMod} & standard \\
Prime self-inverses & \texttt{self\_inverse\_mod\_prime} & standard \\
General involution pairing & \texttt{list\_prod\_mod\_involution} & standard \\
Wilson's theorem & \texttt{wilson\_prime} & standard \\
Wilson converse (prime iff) & \texttt{wilson\_iff\_prime} & standard \\
Fermat's little theorem (unit) & \texttt{fermat\_little} & standard \\
Fermat's little theorem (all $a$) & \texttt{fermat\_little\_all} & standard \\
Reduction to self-inverses & \texttt{unitsProd\_mod\_eq\_selfInv} & standard \\
Unit product squares to $1$ & \texttt{unitsProd\_sq\_mod\_one} & standard \\
Gauss--Wilson for $p^k$ ($p$ odd) & \texttt{gauss\_wilson\_odd\_prime\_pow} & standard \\
Gauss--Wilson for $2p^k$ ($p$ odd) & \texttt{gauss\_wilson\_two\_odd\_prime\_pow} & standard \\
Gauss--Wilson for $2^k$ ($k \ge 3$) & \texttt{gauss\_wilson\_pow\_two} & standard \\
CRT self-inverse multiplicity & \texttt{selfInvList\_length\_mul\_coprime} & standard \\
Coprime composite product & \texttt{gauss\_wilson\_coprime\_mul} & standard \\
Full Gauss--Wilson theorem & \texttt{gauss\_wilson\_iff} & standard \\
\bottomrule
\end{tabular}
\caption{Formal verification audit of \texttt{HexagonPapers.Paper26}. ``standard'' means only \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}.}
\label{tab:verification}
\end{table}

\end{document}